\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}

\newcommand{\C}{\mathbb C}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\wh}{\widehat}

\DeclareMathOperator{\dist}{dist}

\usepackage{esint,bm,mathrsfs}

\title[Gaussian Gabor Phase Retrieval]{Gaussian Gabor Phase Retrieval at Critical Density}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={Gaussian Gabor Phase Retrieval at Critical Density},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
We answer Question 8.8 of Iwen, Krahmer, Melnyk and Wellershoff for Gaussian Gabor measurements on planar lattices. At covolume one a nonzero $L^2(\R)$ signal is determined up to global phase exactly when one sample magnitude equals the sum of all the others. The uniqueness set is then nontrivial, closed and nowhere dense. At covolume below one it is a dense $G_\delta$, and above one it is empty.
\end{abstract}
\maketitle
\section{Introduction}

Let $g(t)=2^{1/4}e^{-\pi t^2}$ and define
\[
 T_x f(t)=f(t-x),\qquad M_\xi f(t)=e^{2\pi i\xi t}f(t),\qquad
 \mathcal Gf(x,\xi)=\langle f,M_\xi T_xg\rangle ,
\]
with inner product linear in the first argument. For a full-rank lattice $\Lambda\subset\R^2$, write $U_\Lambda$ for the set of $f\in L^2(\R;\C)$ such that
\[
 |\mathcal Gh|=|\mathcal Gf|\text{ on }\Lambda
 \quad\Longrightarrow\quad h=\omega f\text{ for some }|\omega|=1 .
\]
The competitor $h$ ranges over the entire Hilbert space. In their contribution to \emph{Phasebook} \cite[Section 8.3, Question 8.8]{P}, Iwen, Krahmer, Melnyk and Wellershoff ask whether this set is dense for rectangular lattices and, if so, to which Baire category it belongs.

Alaifari, Bartolucci, Steinerberger and Wellershoff \cite{A} showed that ambiguous signals are dense for every lattice. Wellershoff \cite[Corollary 3]{W} proved that finite Hermite combinations are uniquely recoverable on uniformly discrete sets of lower Beurling density greater than one. This already gives density of $U_\Lambda$ for covolume below one. We show how to pass to category in this regime and give an exact description at the threshold where the frame argument ceases to apply.

\begin{theorem}\label{main}
Let $v$ be the area of a fundamental cell of $\Lambda$.
\begin{enumerate}
\item If $v<1$, $U_\Lambda$ is a dense $G_\delta$. Its complement is dense and meagre.
\item If $v=1$, $U_\Lambda$ is closed, nowhere dense and contains nonzero signals. It contains zero, and for $f\ne0$ membership is equivalent to
\begin{equation}\label{dom}
 \exists\,\lambda_0\in\Lambda:\quad
 |\mathcal Gf(\lambda_0)|=\sum_{\lambda\in\Lambda\setminus\{\lambda_0\}}
 |\mathcal Gf(\lambda)|.
\end{equation}
\item If $v>1$, $U_\Lambda$ is empty.
\end{enumerate}
\end{theorem}
For $\Lambda=a\Z\times b\Z$ we have $v=ab$. Condition \eqref{dom} forces absolute summability. In proving necessity we must also exclude uniqueness for nonsummable data, for which a pointwise Fourier series at the zero of the Zak transform need not be defined.

\section{The strict density regimes}
\begin{lemma}\label{frame}
Suppose $T:H\to\ell^2(J)$ is bounded and bounded below on a separable complex Hilbert space, with $J$ countable. Its set of uniqueness up to phase from $|Tf|$ is a $G_\delta$.
\end{lemma}
\begin{proof}
Put $\rho(f,h)=\min_{|\omega|=1}\|f-\omega h\|$. Compactness of the circle gives the minimum and the triangle inequality gives joint continuity. For $\delta>0$ consider
\[
 F_\delta=\{f:\exists h,\ |Th|=|Tf|,\ \rho(f,h)\ge\delta\}.
\]
If $f_j\in F_\delta$ converges to $f$, choose witnesses $h_j$. The lower bound and $\|Th_j\|_2=\|Tf_j\|_2$ imply boundedness. Pass to a weakly convergent subsequence with limit $h$. Boundedness of $T$ gives $Th_j\rightharpoonup Th$ in $\ell^2(J)$. For each fixed index $k$, coordinate evaluation is the continuous functional given by the unit vector $e_k$. Therefore
\[
 |(Th)_k|=\lim_j|(Th_j)_k|=\lim_j|(Tf_j)_k|=|(Tf)_k|.
\]
This identifies every coordinate of the limiting magnitudes. Thus
\[
 \lim_j\|Th_j\|_2=\|Tf\|_2=\|Th\|_2 .
\]
Indeed, expanding the squared difference gives
\[
 \|Th_j-Th\|_2^2=\|Th_j\|_2^2+\|Th\|_2^2
 -2\operatorname{Re}\langle Th_j,Th\rangle\longrightarrow0 .
\]
Here weak convergence controls the inner product and equality of the full sample energies controls the first term. The lower bound then gives $h_j\to h$ in norm, so $\rho(f,h)\ge\delta$. Each $F_\delta$ is closed and the uniqueness set is the complement of $\bigcup_{m\ge1}F_{1/m}$.
\end{proof}
The same argument shows that if $f$ is unique and $|Th_j|\to|Tf|$ in $\ell^2$, then $\rho(f,h_j)\to0$. Indeed any subsequence staying a positive distance away admits a further subsequence converging to a competitor at that distance.

The unitary Bargmann transform $\mathcal B$ onto the Fock space of entire functions with norm squared $\int_{\C}|F(z)|^2e^{-\pi|z|^2}\,dA(z)$ satisfies \cite{Gr}
\[
 |\mathcal Gf(x,\xi)|=e^{-\pi(x^2+\xi^2)/2}|\mathcal Bf(x-i\xi)|.
\]
The reflected lattice has lower and upper Beurling densities equal to $1/v$. For $v<1$ the Fock sampling theorem \cite{S,SW} gives the bounds of Lemma~\ref{frame}. Wellershoff's result gives density of $U_\Lambda$. Each closed set $F_{1/m}$ in the proof of Lemma~\ref{frame} is disjoint from $U_\Lambda$ and thus has empty interior. Their countable union $U_\Lambda^c$ is meagre. Density of the complement follows from \cite{A}.

For $v>1$ adjoin a single point off the reflected lattice. The enlarged set is still separated and has upper density below one. The interpolation theorem \cite{S,SW} gives a Fock function vanishing on the original set and equal to one at the added point, since the prescribed weighted data have finite support. Its inverse Bargmann transform $u$ is nonzero and has zero lattice samples. For every $f$, $f+su$ has the same samples and has norm greater than $\|f\|$ for large positive $s$. This excludes uniqueness even at zero.

\section{The critical sample range}
We reduce a lattice of area one to $\Z^2$. Choose an oriented basis matrix $S$ of determinant one. With $\pi(x,\xi)=e^{-\pi i x\xi}M_\xi T_x$, metaplectic covariance \cite{F} gives a unitary $U$ with $U^{-1}\pi(S\lambda)U=\pi(\lambda)$. Thus the magnitudes are those of the integer lattice with signal $U^{-1}f$ and window $U^{-1}g$. The latter has the form
\[
 g_\gamma(t)=C e^{-\pi\gamma t^2},\qquad C\ne0,\quad \operatorname{Re}\gamma>0.
\]
Indeed the generators are chirps, dilations and Fourier transformation. They respectively add an imaginary number to $\gamma$, multiply it by a positive square, and replace it by its reciprocal. All preserve positivity of the real part. The phase relating $\pi$ to $MT$ affects no magnitude. We henceforth use the transformed signal, again denoted by $f$.

Define on the unit square
\[
 Zf(x,y)=\sum_{k\in\Z} f(x-k)e^{2\pi i k y}.
\]
For almost every $x\in[0,1)$ the sequence $(f(x-k))_{k\in\Z}$ is square summable, since Tonelli's theorem and translation give
\[
 \int_0^1\sum_k |f(x-k)|^2\,dx
 =\sum_k\int_{-k}^{1-k}|f(u)|^2\,du=\|f\|_2^2 .
\]
Parseval in $y$ identifies the left side with $\|Zf\|_2^2$. For surjectivity, given a function $F$ in $L^2$ of the square, prescribe
\[
 f(x-k)=\int_0^1 F(x,y)e^{-2\pi i k y}\,dy,\qquad 0\le x<1 .
\]
These prescriptions use disjoint half-open intervals. The same norm calculation shows $f\in L^2(\R)$, and completeness of the Fourier basis in $y$ gives $Zf=F$ almost everywhere.

For integers $m,n$ the modulation factor $e^{2\pi i n(x-k)}$ is independent of $k$. Replacing $k+m$ by $j$ in the remaining sum gives
\begin{align*}
 Z(M_nT_mg_\gamma)(x,y)
 &=e^{2\pi i nx}\sum_k g_\gamma(x-k-m)e^{2\pi i ky}\\
 &=e^{2\pi i(nx-my)}\sum_jg_\gamma(x-j)e^{2\pi i jy}
 =e^{2\pi i(nx-my)}G(x,y),
\end{align*}
where $G=Zg_\gamma$. Unitarity and the first-variable convention now give
\[
 \langle f,M_nT_mg_\gamma\rangle
 =\int_{[0,1)^2}Zf(x,y)\overline{G(x,y)}e^{-2\pi i(nx-my)}\,dx\,dy.
\]
Hence the samples are the Fourier coefficients at $(n,-m)$ of $H=Zf\,\overline G$. Both Zak factors acquire the multiplier $e^{2\pi i y}$ under $x\mapsto x+1$ and are periodic in $y$, so $H$ is periodic.

\begin{lemma}
On the unit torus $|G(z)|\asymp_\gamma |C|\dist(z,z_*)$ with $z_*=(1/2,1/2)$.
\end{lemma}
\begin{proof}
Set $\tau=i\gamma$ and $\vartheta(w)=\sum_{k\in\Z}e^{\pi i\tau k^2+2\pi ikw}$. Then
$G(x,y)=Ce^{-\pi\gamma x^2}\vartheta(y-\tau x)$.
Since $\operatorname{Im}\tau>0$ the series converges locally uniformly. It is nonzero as a function since its constant Fourier coefficient is one. Pairing indices $k$ and $-1-k$ gives a zero at $(1+\tau)/2$. Reindexing gives
\[
 \vartheta(w+1)=\vartheta(w),\qquad
 \vartheta(w+\tau)=e^{-\pi i\tau-2\pi iw}\vartheta(w).
\]
Choose a translate of the parallelogram with vertices $0,1,1+\tau,\tau$ whose boundary avoids the discrete zero set. This ordering is positive because the real determinant of the two edge vectors $1,\tau$ is $\operatorname{Im}\tau=\operatorname{Re}\gamma>0$. Write $a$ for the translated initial vertex and $L=\vartheta'/\vartheta$. Logarithmic differentiation gives
\[
 L(w+1)=L(w),\qquad L(w+\tau)=L(w)-2\pi i .
\]
The integrals along the two edges parallel to $\tau$ cancel by the first identity and opposite orientations. The top edge runs from $a+1+\tau$ to $a+\tau$, so the contribution of the remaining edges is
\[
 \int_a^{a+1} L(w)\,dw-\int_a^{a+1} L(w+\tau)\,dw
 =\int_a^{a+1}2\pi i\,dw=2\pi i .
\]
The argument principle counts exactly one zero with multiplicity. It is therefore simple. The map $(x,y)\mapsto y-\tau x$ is real-linearly invertible and sends $z_*$ to $(1-\tau)/2$, equivalent to that zero. In a neighborhood of the corresponding zero $w_0$, factor $\vartheta(w)=(w-w_0)Q(w)$ with $Q$ holomorphic and $Q(w_0)\ne0$. There the modulus of $Q$ is bounded above and away from zero. The invertible real-linear change of variables compares $|w-w_0|$ with Euclidean distance to $z_*$, and the Gaussian prefactor is continuous and nonvanishing on the square. This gives the local comparison, and compactness away from the zero gives the global one.
\end{proof}

Put $h(z)=H(z+z_*)$, $d(z)=\dist(z,0)$ on $\T^2$, and $c_k=\wh h(k)$. For $k=(n,-m)$ the sample acquires exactly the factor $(-1)^{n+m}$. The correspondence $f\mapsto h$ is linear and one-to-one onto
\begin{equation}\label{range}
 \mathcal R=\{h\in L^2(\T^2):h/d\in L^2(\T^2)\}.
\end{equation}
Indeed the lemma gives $\|h/d\|_2\asymp\|f\|_2$, and division of the translate by $\overline G$ off its single zero produces an $L^2$ function on the square for each $h\in\mathcal R$. Surjectivity of $Z$ finishes the verification. In particular zero is unique. A trigonometric polynomial $p$ belongs to $\mathcal R$ exactly when $p(0)=0$. Sufficiency follows from $|p(z)|=O(d(z))$, and necessity from the divergence of $\int_0^\eps r^{-2}r\,dr$. Thus any finite coefficient change of total sum zero is admissible.

\section{A boundary identity without absolute summability}
\begin{lemma}\label{abel}
For $h\in\mathcal R$,
\[
 \lim_{t\downarrow0}\sum_{k\in\Z^2}e^{-4\pi^2t|k|^2}c_k=0 .
\]
\end{lemma}
\begin{proof}
The sum converges absolutely for $t>0$ by Cauchy--Schwarz. By the Gaussian Fourier integral and Parseval it equals $\int h(z)K_t(z)\,dz$, since the periodic heat kernel $K_t$ is real and even. Explicitly,
\[
 K_t(z)=\sum_{\ell\in\Z^2}(4\pi t)^{-1}e^{-|z+\ell|^2/(4t)} .
\]
On the centered unit square $d(z)=|z|$. The squared weighted norm of the central term is bounded by
\[
 (4\pi t)^{-2}\int_{\R^2}|z|^2 e^{-|z|^2/(2t)}\,dz=O(1)
\]
by scaling. For $\ell\ne0$, $|z+\ell|\ge|\ell|/2$, so the other terms together are $O(t^{-1}e^{-c/t})$ uniformly for $0<t\le1$, with an absolute $c>0$. Consequently $\|dK_t\|_2$ stays bounded and its norm on $d\ge\eta$ tends to zero for each $\eta>0$. More explicitly, the pairing satisfies
\begin{align*}
 \left|\int hK_t\right|
 &\le\|\ind_{\{d<\eta\}}h/d\|_2\|dK_t\|_2
 +\|h/d\|_2\|\ind_{\{d\ge\eta\}}dK_t\|_2 .
\end{align*}
Taking the upper limit as $t\downarrow0$ for fixed $\eta$ leaves a bound of $C'\|\ind_{\{d<\eta\}}h/d\|_2$. This tends to zero as $\eta\downarrow0$.
\end{proof}
For $c\in\ell^1$ this gives $\sum c_k=0$. Also no nonzero sequence in the range can lie on one ray, since after rotation a single positive term obstructs the limit. If after rotation $c_j>0$ and $c_k\le0$ for every $k\ne j$, write $\rho_t(k)=e^{-4\pi^2t|k|^2}$. Then
\[
 \sum_{k\ne j}\rho_t(k)|c_k|=\rho_t(j)c_j-\sum_k\rho_t(k)c_k\longrightarrow c_j.
\]
The left side increases to $\sum_{k\ne j}|c_k|$ by monotone convergence. In this case the boundary limit itself proves absolute summability.

\section{Classification of the phases}
Suppose $|c_j|=\sum_{k\ne j}|c_k|$ for nonzero data. The coefficients are absolutely summable and $\sum_{k\ne j}c_k=-c_j$. Put $\omega=-c_j/|c_j|$. Then
\[
 \sum_{k\ne j}(|c_k|-\operatorname{Re}(\overline\omega c_k))=0.
\]
Each summand is nonnegative, so each nonzero term other than $c_j$ has direction $\omega$. Every competitor has the same moduli and satisfies the same boundary identity. Its coefficients thus differ by a single phase. Injectivity in \eqref{range} proves sufficiency.

For necessity assume \eqref{dom} fails. We construct a change of finitely many coefficients preserving moduli and their sum. By \eqref{range} the resulting sequence comes from an actual signal.

\subsection*{Two entries off a common line}
Choose noncollinear entries $u,v$ and let $s=u+v\ne0$. Reflect the pair across $\R s$ by setting
\[
 u'=(s/\overline s)\overline u,\qquad v'=(s/\overline s)\overline v.
\]
The new sum is $s$ and both lengths are preserved. At least one entry changes, since otherwise both would be on the reflection axis. A third nonzero coefficient exists, since for just two entries Lemma~\ref{abel} would give $u+v=0$. That unchanged entry forces any global phase to be one, which is impossible.

\subsection*{All entries on a common line}
Rotate to real coefficients. Both signs occur, and if one sign occurred only once the last consequence of Lemma~\ref{abel} would imply \eqref{dom}. Choose entries $A,B,-C,-D$ with $A,B,C,D>0$. For $0<\delta<2\min(A,B,C,D)$ we have
\[
 |A-B|<A+B-\delta<A+B .
\]
For clarity let $s=A+B-\delta$ and put
\[
 u=\frac{s^2+A^2-B^2}{2s},\qquad
 v=\sqrt{A^2-u^2}.
\]
The identity $4s^2(A^2-u^2)=((A+B)^2-s^2)(s^2-(A-B)^2)>0$ shows $v>0$. The entries $u+iv$ and $s-u-iv$ have lengths $A$ and $B$, since $(s-u)^2+v^2=s^2-2su+A^2=B^2$. Their sum is $s>0$ and neither is real, so they are noncollinear. Similarly take two vectors of lengths $C,D$ with sum $C+D-\delta$ and negate them. The four new lengths agree with the old ones and the two changes in the resultant cancel. The new family is noncollinear and cannot be a rotation of the original one. Undoing the initial rotation gives the desired competitor.

\section{Topology at critical density}
On the range, equality in \eqref{dom} can be replaced by dominance, since dominance forces summability and the zero sum gives the reverse inequality. Put
\[
 C_j=\{c\in\ell^2:\sum_{k\ne j}|c_k|\le|c_j|\}.
\]
Each $C_j$ is closed by testing every finite partial sum. Their union is also closed. Indeed if $c^{(l)}\to c\ne0$ with $c^{(l)}\in C_{j_l}$, then
\[
 \|c^{(l)}\|_2^2
 =|c^{(l)}_{j_l}|^2+\sum_{k\ne j_l}|c^{(l)}_k|^2
 \le |c^{(l)}_{j_l}|^2+\left(\sum_{k\ne j_l}|c^{(l)}_k|\right)^2
 \le 2|c^{(l)}_{j_l}|^2 .
\]
Indices escaping every finite set would give $|c^{(l)}_{j_l}|\le\|c^{(l)}-c\|_2+|c_{j_l}|\to0$. Thus one index recurs on a subsequence and its cone contains the limit. Zero belongs to every cone. The sample map is continuous into $\ell^2$ by boundedness of $G$ and Parseval, so the uniqueness set is closed.

Density of ambiguous signals \cite{A} already gives empty interior. Directly, for a nonzero unique sequence fix a nonzero entry of phase $\omega$ and leave it unchanged. All original entries lie on $\R\omega$. Adding $i\eps\omega$ and $-i\eps\omega$ at two other distinct indices moves both entries off this line for every $\eps>0$, even if neither was zero. The increment has sum zero and is $\eps$ times a fixed polynomial in \eqref{range}, so its preimage has norm $O(\eps)$. At zero use a small multiple of $(1,i,-1-i)$ at three frequencies. Finally a polynomial with coefficients $1,-1$ at two distinct frequencies belongs to \eqref{range} and satisfies \eqref{dom}. It yields a nonzero unique signal. Unitary covariance transfers all these conclusions to the original lattice, completing Theorem~\ref{main}.

\Needspace{5\baselineskip}
\section*{Lean formalization}
Lean 4 source files associated with this paper are available in the
\href{https://github.com/alizeisnotalice/PTZ-Lean/tree/main/Papers/gaussian-gabor-phase-retrieval-at-critical-density}{PTZ Lean repository}. The files include auxiliary results and results stated under explicit hypotheses. Their coverage of the theorems in this paper has not been independently verified, and a complete formal verification of the paper is not claimed.

\section*{Declaration of AI use}
OpenAI Codex assisted with mathematical reasoning, literature searches, drafting and typesetting. The authors are responsible for the statements, proofs and references in this manuscript.

\end{document}